\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts,mathrsfs}}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Strict locality and Gibbs stationarity in fermion rings},pdfauthor={Mark Gladden},pdfsubject={C121 / CXS61-12u}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\D}{\mathcal D}
\newcommand{\Lgen}{\mathcal L_*}
\newcommand{\PH}{\mathcal P_H}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\av}[1]{\left\langle#1\right\rangle_\beta}

\title{Strict locality and Gibbs stationarity in fermion rings}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We ask how the support of Lindblad jumps constrains exact stationarity of a fermionic Gibbs state when the coherent Hamiltonian is unrestricted. For a dimerized free ring with \(n\) complex modes, exact Gibbs stationarity at any finite inverse temperature \(\beta>0\) forces every jump to be scalar if each jump is an arbitrary polynomial in at most \(r\) consecutive Majoranas and \(n\ge2r\). The proof extracts a positive derivative Gram matrix from the original nonlinear jumps and rules out a finite thermal interpolation; it does not assume Gaussian dynamics. For a specified density-interacting family, energy witnesses also exclude two- and three-Majorana noise on explicit high-temperature intervals uniformly in system size. For its six-mode member at coupling \(1/2\), we determine a sharp asymptotic exponent: the optimal trace-norm stationarity defect among four-Majorana baths of unit centered strength is \(\Theta(\beta^6)\). A positive covariance cancels the full relevant degenerate-block response through fifth order, and a universal dual witness gives the matching lower exponent. The sufficient intervals and prefactors are explicit but conservative. These results allow spatially inhomogeneous baths and concern instantaneous stationarity, without a mixing-time or steady-state-distance conclusion.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
How much spatial support must a dissipative jump have to preserve a prescribed fermionic Gibbs state exactly? We ask this question while allowing \emph{any} Hermitian coherent correction \(K\). The restriction is on the individual effective Lindblad jumps: each belongs to the complete complex algebra of a short Majorana interval. The bath may overlap throughout the ring, vary from one interval to another, and contain nonlinear operators. Exact stationarity is the requirement; no detailed-balance, uniqueness or mixing assumption is imposed.

Two results give complementary answers. For the dimerized free ring, Theorem~\ref{thm:free} excludes every non-scalar bath with range at most \(r\) when \(n\ge2r\), at every finite positive inverse temperature. The target is Gaussian, but its dissipative dynamics need not be. A positive Gram matrix of graded derivatives reduces occupation stationarity to a finite thermal interpolation that interval support makes impossible. A three-mode control shows that the condition cannot uniformly be replaced by \(n\ge2r-1\); sharpness for every \(r\) remains open.

For one interacting six-mode ring, Theorem~\ref{thm:optimal} determines the optimal defect exponent at fixed total noise strength: \(\Theta(\beta^6)\) for four-Majorana support as \(\beta\downarrow0\). Its proof combines a positive covariance attaining sixth order with an energy witness excluding higher-order improvement by any allowed bath. Size-uniform high-temperature exclusions for two- and three-Majorana intervals, Theorem~\ref{thm:uniform}, connect the free obstruction to this finite optimization. Their sufficient temperature windows are small; none of these interacting statements is an all-temperature extensive-support theorem.

The general coherent-control criterion is spectral stabilizability, due to Linowski, Rudnicki and Gneiting~\cite{linowski2023}: all drift inside equal-eigenvalue blocks must vanish. Carlen, Huse and Lebowitz obtain a complementary Gibbs obstruction for an ergodic dissipator on one boundary subsystem~\cite{carlen2025}. Their boundary and ergodicity assumptions differ from the overlapping, possibly nonergodic baths considered here.

For free targets, the quasi-free analysis of Barthel and Zhang~\cite{barthel2022} and the finite-range Fourier analysis of Zhang and Barthel~\cite{zhang2022} provide relevant covariance background. Zhang and Barthel also discuss a local-polynomial-jump obstruction for pure partially filled Fermi-sea states~\cite{zhang2024irreducibility}, Proposition~9.2. Our finite-ring result concerns faithful positive-temperature states and a discrete node-count threshold; its necessary Gram constraint does not assume closure of covariance dynamics. In the interacting problem, local covariance optimization is an established method~\cite{tupkary2024}. The population/coherence consistency analysis of Sarma et al.~\cite{sarma2026} is a further methodological comparison, but their expansion is in system--bath coupling, whereas ours is in inverse temperature.

It is also essential to distinguish strict effective-jump support from local microscopic system--bath coupling. For number-conserving quadratic systems with identical site baths, Shiraishi, Nakagawa and Mori derive a thermodynamically consistent \emph{quasilocal} generator represented by energy-mode jumps~\cite{shiraishi2026}. Exact filtered Gibbs constructions~\cite{chen2025,chenNature2025}, and fermionic samplers with spatially decaying jumps~\cite{smid2025,tong2025}, likewise allow tails beyond any fixed interval. Controlled truncation~\cite{hahn2026} and quasilocal effective generators in system--bath algorithms~\cite{ding2026} therefore address different locality and error models. Our obstruction does not give a complexity lower bound for approximate Gibbs preparation.

Table~\ref{tab:regimes} states the regimes and their quantifiers. Section~\ref{sec:model} fixes the model and eliminates the coherent-control freedom. Sections~\ref{sec:free}--\ref{sec:optimal} give the free, uniform interacting and finite optimal-defect proofs. Section~\ref{sec:verification} distinguishes conventional arguments, exact computational certificates and the supplied partial formal coverage.

\begin{table*}[t]
\centering\small
\caption{Established regimes in the common model. \(n\) counts complex fermion modes; \(r\) counts consecutive Majorana coordinates. Every exclusion concerns the complete complex local algebra and unrestricted \(K\). The two size-uniform witness bounds are not size-uniform trace-norm bounds.}
\label{tab:regimes}
\begin{tabularx}{\textwidth}{@{}p{0.20\textwidth}p{0.20\textwidth}p{0.19\textwidth}X@{}}
\toprule
Hamiltonian / noise & Size and coupling & Inverse temperature & Conclusion\\
\midrule
Free ring, range \(r\) & \(n\ge2r,\ \lambda=0\) & every finite \(\beta>0\) & Exact Gibbs stationarity forces scalar jumps (Theorem~\ref{thm:free}).\\
Free positive control & \(n=3,\ r=2,\ \lambda=0\) & \(0<\beta\le1/2\) & Explicit nonzero local noise with coherent correction preserves the Gibbs state (Proposition~\ref{prop:control}).\\
Interacting, range two & \(n\ge8,\ 49/100\le\lambda\le1/2\) & \(0<\beta\le2^{-43}\) & Witness drift at least \(\beta^2 S/10\); hence no nonzero exact bath.\\
Interacting, range three & \(n\ge12,\ \lambda=1/2\) & \(0<\beta\le2^{-78}\) & Witness drift at least \(\beta^3 S/2000\); hence no nonzero exact bath.\\
Interacting, range four & \(n=6,\ \lambda=1/2,\ S=1\) & \(0<\beta\le2^{-70}\) & Optimal trace-norm defect between \(\beta^6/(3.75\cdot10^9)\) and \(51000\beta^6\). Upper construction valid to \(1/256\).\\
\bottomrule
\end{tabularx}
\end{table*}

\begin{figure*}[t]
\centering\includegraphics[width=0.92\textwidth]{figures/free_interpolation.pdf}
\caption{The finite-node mechanism at $n=8$, $r=4$ and $\beta=1$. Alternating bonds carry couplings $2$ and $1$; the highlighted interval contains four Majoranas. Its support bounds $\deg s\le1$ and $\deg p\le2$, while the ring supplies five distinct squared energies $y=5-4\cos(2\pi j/n)$. Exact stationarity would require $F_1s=p$ at those nodes. Lemma~\ref{lem:interpolation}, rather than equation counting or a numerical fit, forces $s=p=0$. The continuous curve only displays the thermal function.}\label{fig:free}
\end{figure*}

\section{Model, locality and coherent control}\label{sec:model}
\subsection{Fermion rings and allowed noise}
There are \(n\) complex modes, represented on the full \(2^n\)-dimensional Fock space by \(2n\) Hermitian Majoranas,
\begin{equation}
\{\gamma_j,\gamma_k\}=2\delta_{jk}I,\qquad
\gamma_{j+2n}=\gamma_j .
\label{eq:car}
\end{equation}
Cyclic products retain their directed fermionic signs. Put \(Z_x=i\gamma_{2x}\gamma_{2x+1}\), and consider
\begin{equation}
\begin{split}
H_{n,\lambda}
&=\frac i2\sum_{j=0}^{2n-1}J_j\gamma_j\gamma_{j+1}
 +\lambda\sum_{x=0}^{n-1}Z_xZ_{x+1},\\
J_{2x}&=2,\qquad J_{2x+1}=1 .
\end{split}\label{eq:H}
\end{equation}
The free Hamiltonian is \(H_{n,0}\). These couplings fix the energy units. Write
\begin{equation}
\rho_{\beta,n,\lambda}
=\frac{e^{-\beta H_{n,\lambda}}}{Z_{\beta,n,\lambda}},
\qquad
\tau(X)=2^{-n}\Tr X,
\label{eq:gibbs}
\end{equation}
with \(Z_{\beta,n,\lambda}=\Tr e^{-\beta H_{n,\lambda}}\).
We suppress the size and coupling labels when they are fixed. The target is always the full-Fock Gibbs state, not a state restricted to one parity sector. We use \(\Tr\) for the Fock-space trace and \(\tr\) for auxiliary matrix traces.

A range-\(r\) jump is an element of the complex algebra generated by some cyclic interval of at most \(r\) consecutive Majoranas. This is an interval-length restriction; arbitrary polynomial degree within that finite algebra, complex coefficients, odd and even components, identity shifts and wrapped intervals are allowed. It is not the number of nonzero coordinates in a monomial. Nor is it spin-site locality under a Jordan--Wigner representation: odd fermionic operators can carry spin strings.

For a finite jump family, rates absorbed into \(L_\alpha\), let
\begin{equation}
\begin{split}
\Lgen(X)&=-i[K,X]+\D(X),\\
\D(X)&=\sum_\alpha
\left(L_\alpha XL_\alpha^\dagger
-\tfrac12\{L_\alpha^\dagger L_\alpha,X\}\right).
\end{split}\label{eq:GKLS}
\end{equation}
We write \(\D_L\) for the single-jump summand associated with \(L\).
The Hermitian \(K\) is unrestricted in support and norm. It may include \(H_{n,\lambda}\), which commutes with the target. The bath need not be translation invariant or satisfy detailed balance, KMS symmetry, termwise stationarity, primitivity or uniqueness of the stationary state. Its coefficients may depend on \(n\) and \(\beta\).

This is a permissive algebraic noise class. A parity-covariant fermionic dynamics is a physically relevant subclass, realized by parity-homogeneous jumps and an even coherent Hamiltonian. Our obstructions apply to that subclass as well. Both positive constructions below permit this parity choice. Odd jumps need not be local spin operators after a Jordan--Wigner transformation; strict CAR support is the locality convention throughout. We make no microscopic realization or bounded-control claim.

For quantitative comparisons remove scalar parts and define
\begin{equation}
\begin{split}
\widetilde L_\alpha&=L_\alpha-\tau(L_\alpha)I,\\
S&=\sum_\alpha\tau(\widetilde L_\alpha^\dagger\widetilde L_\alpha).
\end{split}\label{eq:S}
\end{equation}
Scalar shifts contribute a commutator that can be absorbed in \(K\).
Thus \(S=0\) precisely when all jumps are scalar. Fixing \(S=1\) prevents a small defect obtained solely by slowing all noise. The norm \(\norm{X}_1=\Tr\sqrt{X^\dagger X}\) is the ordinary, unhalved trace norm; an unsubscripted operator norm is the spectral norm.

\subsection{The part coherent control cannot remove}\label{sec:pinching}
Let \(H=\sum_E E P_E\), and define energy pinching
\begin{equation}
\PH(X)=\sum_E P_E X P_E .
\label{eq:pinch}
\end{equation}
At finite \(\beta>0\), \(H\) and \(\rho_\beta\) have the same eigenspaces. The spectral criterion of Ref.~\cite{linowski2023}, Proposition~1, gives
\begin{equation}
\exists K=K^\dagger:\ \Lgen(\rho_\beta)=0
\quad\Longleftrightarrow\quad
\PH\D(\rho_\beta)=0 .
\label{eq:criterion}
\end{equation}
It includes off-diagonal matrix entries \emph{inside} degenerate energy blocks. Scalar tests against powers of \(H\) generally provide fewer conditions.

For clarity, the same elementary construction also gives the fixed-bath identity
\begin{equation}
\inf_{K=K^\dagger}\norm{-i[K,\rho_\beta]+\D(\rho_\beta)}_1
=\norm{\PH\D(\rho_\beta)}_1 .
\label{eq:minimumK}
\end{equation}
Pinching is contractive on Hermitian matrices and kills every commutator with \(\rho_\beta\), which proves the lower inequality. In an energy basis, with Gibbs eigenvalues \(p_a\), set
\begin{equation}
K_{ab}=-i\frac{\D(\rho_\beta)_{ab}}{p_b-p_a}
\quad(E_a\ne E_b),\qquad
K_{ab}=0\quad(E_a=E_b).
\label{eq:repair}
\end{equation}
This is Hermitian and cancels exactly the off-block drift. Equivalently it is the sum of \(-iP_E\D(\rho_\beta)P_F/(p_F-p_E)\) over \(E\ne F\). If the drift is parity even, every summand commutes with parity, so the repair can be even; the same reasoning preserves cell-translation symmetry when present. No uniform bound on its norm or support is asserted.

Equivalently, every Hermitian \(W\) commuting with \(H\) satisfies
\begin{equation}
\Tr\bigl(W\Lgen(\rho_\beta)\bigr)
=\Tr\bigl(W\D(\rho_\beta)\bigr).
\label{eq:witness}
\end{equation}
A common positive response to all non-scalar local jumps therefore excludes exact stationarity. The following sections use this standard separation principle in two different ways.

\section{An extensive obstruction for the free ring}\label{sec:free}
\begin{theorem}[Free-ring support obstruction]\label{thm:free}
Let \(\lambda=0\), \(r\ge1\), \(n\ge2r\), and \(0<\beta<\infty\). If every jump in \eqref{eq:GKLS} has range at most \(r\), then
\begin{equation}
\begin{gathered}
\Lgen(\rho_{\beta,n,0})=0
\\ \Longrightarrow\quad
L_\alpha\in\C I\ \text{for all }\alpha,\quad [K,H_{n,0}]=0.
\end{gathered}
\label{eq:free_statement}
\end{equation}
\end{theorem}
Consequently, every realization of nonzero exact Gibbs-preserving dissipation by interval-supported jumps contains at least one non-scalar jump whose shortest containing interval has length
\begin{equation}
r_{\rm max}\ge\lfloor n/2\rfloor+1 .
\label{eq:necessaryrange}
\end{equation}
There are \(2n\) Majoranas, so the required interval exceeds one quarter of their circumference. If every jump is supported on \(R\) consecutive complex fermion sites, then \(r\le2R\) and \(n\ge4R\) is sufficient for exclusion. The corresponding necessary condition is \(R>n/4\). Neither statement says that every jump must be long.

The proof has two steps. First, occupation stationarity turns the original nonlinear jumps into a positive banded Gram matrix of graded Majorana derivatives. Second, interval support bounds two polynomial degrees, while exact thermal balance requires an interpolation at the ring's distinct energies. A positive-pole identity forces the Gram matrix to vanish. Faithfulness then makes every jump scalar.

\subsection{An occupation identity for nonlinear jumps}
Let \(P\) be total parity. Since the Gibbs state is even, averaging the generator with its parity conjugate preserves stationarity. Replacing each jump by its even and odd components gives the same average, with the support bound unchanged. If both components are scalar, the original jump is scalar. It therefore suffices to treat parity-homogeneous jumps.

For a jump of parity \(p\), write \(\sigma=(-1)^p\) and use the standard Clifford derivatives (see Carlen and Maas~\cite{carlenmaas2012}, Sec.~2.3)
\begin{equation}
\begin{gathered}
d_jL=\tfrac12(\gamma_jL-\sigma L\gamma_j),\\
G_{jk}=\sum_\alpha
\Tr\!\left(\rho_\beta(d_jL_\alpha)^\dagger d_kL_\alpha\right).
\end{gathered}
\label{eq:gram}
\end{equation}
This is a positive semidefinite Gram matrix. Graded commutation makes \(d_jL=0\) outside the CAR support of \(L\), so \(G\) has the cyclic bandwidth inherited from the interval length. Faithfulness of \(\rho_\beta\) gives
\begin{equation}
\tr G=0\quad\Longrightarrow\quad d_jL_\alpha=0
\quad\text{for all }j,\alpha .
\label{eq:gradzero}
\end{equation}
Expansion in the Clifford monomial basis then implies that each \(L_\alpha\) is scalar. An odd scalar component must be zero.

Let \(b\) be a normalized quasiparticle annihilator with energy \(\epsilon>0\), and set \(f=(1+e^{\beta\epsilon})^{-1}\). With
\(\delta_bL=bL-\sigma Lb\), the identity needed below is
\begin{equation}
\Tr\!\left(b^\dagger b\,\D_L(\rho_\beta)\right)
=(1-f)\norm{\delta_bL}_{\rho_\beta}^2
-f\norm{\delta_{b^\dagger}L}_{\rho_\beta}^2 ,
\label{eq:occupation}
\end{equation}
where \(\norm{A}_{\rho}^2=\Tr(\rho A^\dagger A)\).
To verify it, factor the Gaussian target in this mode as
\(\diag(1-f,f)\otimes\rho_{\rm rest}\), and write
\(L=\begin{pmatrix}A&B\\ C&D\end{pmatrix}\).
If \(T=\Tr[\rho_{\rm rest}(D-\sigma A)^\dagger(D-\sigma A)]\), direct multiplication gives
\begin{align}
\norm{\delta_bL}_\rho^2&=\Tr(\rho_{\rm rest}C^\dagger C)+fT,\nonumber\\
\norm{\delta_{b^\dagger}L}_\rho^2
&=\Tr(\rho_{\rm rest}B^\dagger B)+(1-f)T .
\label{eq:block}
\end{align}
The \(T\) terms cancel in \eqref{eq:occupation}, leaving the gain minus loss of the occupation. Nothing in this calculation assumes linear or quadratic \(L\).

Every quasiparticle occupation commutes with \(\rho_\beta\), so its coherent drift vanishes for arbitrary \(K\). We only use occupation stationarity as a necessary condition. At degeneracies, these scalar tests alone would not prove that a candidate bath is stationary.

\subsection{The finite momentum constraint}
Write \(H_{n,0}=(i/4)\sum_{jk}D_{jk}\gamma_j\gamma_k\), with real antisymmetric \(D\), and let \(h=iD\). For the cell plane wave \(v_{2x+a}=n^{-1/2}e^{iqx}u_a\), its two-dimensional symbol is
\begin{equation}
\begin{split}
h(q)&=\begin{pmatrix}
0&i(2-e^{-iq})\\-i(2-e^{iq})&0
\end{pmatrix},\\
\epsilon(q)&=\sqrt{5-4\cos q},\qquad
P_\pm(q)=\tfrac12\bigl(I\pm h(q)/\epsilon(q)\bigr),
\end{split}\label{eq:bloch}
\end{equation}
at \(q=2\pi j/n\). In the full coordinate convention, \(hv=-\epsilon v\) corresponds to
\(b=v^{\mathsf T}\gamma/\sqrt2\) and \([H,b]=-\epsilon b\). In particular,
\(\delta_bL=\sqrt2\sum_jv_jd_jL\); this fixes the normalization in the next equation.

Average \(G\) over translations by two Majoranas. This preserves positivity, support bandwidth, total trace and all quasiparticle population drifts. The original bath need not share this symmetry. Write \(\overline G\) for the averaged matrix and define its symbol by
\begin{equation}
G_{ab}(q)=\sum_{d\in\mathbb Z_n}\overline G_{a,2d+b}e^{iqd},
\qquad a,b\in\{0,1\}.
\label{eq:Gsymbol}
\end{equation}
This uses the plane-wave convention in \eqref{eq:bloch}. The symbol is PSD at the physical momenta, with no off-grid positivity assumption.

Let \(R(q)\) be the dissipative population drift of the negative-\(h(q)\) mode, and put \(f_q=(1+e^{\beta\epsilon(q)})^{-1}\). Equation~\eqref{eq:occupation} gives
\begin{equation}
\begin{split}
R(q)=2\bigl[&(1-f_q)\tr(P_-(q)G(q))\\
&-f_q\tr(P_+(-q)G(-q))\bigr].
\end{split}\label{eq:population}
\end{equation}
Both the negative momentum in the creation term and the factor two are essential. They follow from the CAR convention above and are checked against full-Fock calculations in the companion.

Set
\begin{align}
T(q)&=\tfrac12\bigl(\tr G(q)+\tr G(-q)\bigr),\nonumber\\
U(q)&=\tfrac12\bigl(\tr[h(q)G(q)]+\tr[h(-q)G(-q)]\bigr).
\label{eq:TU}
\end{align}
They are real even Laurent polynomials. For every nonzero coefficient, use the unique short integer representative of its cyclic displacement; the support bound and \(n\ge2r\) make this choice unambiguous. A same-sublattice coefficient requires \(|2d|\le r-1\), so the degree of \(T\) is at most \(a=\lfloor(r-1)/2\rfloor\). For the \(01\) coefficient the constraint is \(|2d+1|\le r-1\). In \(\tr(hG)\), multiplication by the constant and one-cell factors of \(h(q)\) yields frequencies of magnitude at most \(b=\lfloor r/2\rfloor\). This bounds the degree of \(U\).
As even Laurent polynomials are polynomials in \(\cos q\), there are real polynomials \(s,p\) such that
\begin{equation}
\begin{gathered}
y=5-4\cos q,\qquad T(q)=s(y),\qquad U(q)=p(y),\\
\deg s\le a,\qquad\deg p\le b.
\end{gathered}\label{eq:degrees}
\end{equation}
For \(r=1\), \(U=0\), which only strengthens the conclusion. This displacement count uses the original Majorana range, rather than a relaxed cell range.

Adding \eqref{eq:population} at \(q\) and \(-q\) gives
\begin{equation}
\begin{gathered}
\frac{\epsilon(q)}2\bigl(R(q)+R(-q)\bigr)
=F_\beta(y)s(y)-p(y),\\
F_\beta(y)=\sqrt y\,\tanh(\beta\sqrt y/2).
\end{gathered}
\label{eq:thermalrelation}
\end{equation}
Thus stationarity requires \(F_\beta s=p\) at every distinct squared energy. The ring supplies \(\lfloor n/2\rfloor+1\) distinct positive nodes. Under \(n\ge2r\), this is at least
\(r+1=a+b+2\).

\subsection{Positive thermal interpolation}
\begin{lemma}[Finite thermal noninterpolation]\label{lem:interpolation}
Let \(a\ge0\), \(b\in\{a,a+1\}\), and \(\beta>0\). At any \(M=a+b+2\) distinct positive real nodes \(y_1,\ldots,y_M\), the equations
\[
\begin{gathered}
F_\beta(y_j)s(y_j)=p(y_j),\qquad s,p\in\R[y],\\
\deg s\le a,\qquad\deg p\le b,
\end{gathered}
\]
imply \(s=p=0\).
\end{lemma}
\begin{proof}
The classical product for \(\cosh\), differentiated logarithmically~\cite{dlmf}, gives
\begin{equation}
F_\beta(y)=\frac4\beta\sum_{k=0}^\infty\frac{y}{y+\alpha_k},
\qquad
\alpha_k=\left(\frac{(2k+1)\pi}{\beta}\right)^2.
\label{eq:poles}
\end{equation}
This is the standard positive-pole structure underlying the argument; rational thermal approximation has an established literature~\cite{moussa2016}.
Let
\(\Omega(z)=\prod_{j=1}^M(z-y_j)\) and \(w_j=1/\Omega'(y_j)\).
Barycentric interpolation annihilates polynomials of degree at most \(M-2\). Since \(\deg(sp)\le M-2\), the assumed equalities imply
\begin{equation}
0=\sum_jw_js(y_j)p(y_j)
=\sum_jw_jF_\beta(y_j)s(y_j)^2.
\label{eq:annihilate}
\end{equation}
For \(h(z)=zs(z)^2\), the degree is at most \(M-1\). The partial-fraction identity for \(h/\Omega\), evaluated at \(-\alpha\), yields
\begin{equation}
\sum_j\frac{w_jy_js(y_j)^2}{y_j+\alpha}
=\frac{\alpha s(-\alpha)^2}{\Omega(-\alpha)}.
\label{eq:partial}
\end{equation}
Combining the last two identities with \eqref{eq:poles} gives
\begin{equation}
\begin{split}
(-1)^M\sum_jw_jF_\beta(y_j)s(y_j)^2
&=\frac4\beta\sum_{k=0}^\infty
\frac{\alpha_ks(-\alpha_k)^2}
{\prod_j(\alpha_k+y_j)} .
\end{split}\label{eq:positive}
\end{equation}
All terms on the right are nonnegative. A nonzero polynomial \(s\) cannot vanish at every one of the infinitely many \(-\alpha_k\), so the sum is strictly positive. It converges: its summand is
\(O(\alpha_k^{1+2a-M})\), at worst \(O(\alpha_k^{-1})\), and \(\alpha_k\) grows quadratically. This contradicts \eqref{eq:annihilate}. Hence \(s=0\), and interpolation at more than \(b\) nodes gives \(p=0\).
\end{proof}
The squares in \eqref{eq:positive} are nonnegative because \(s\) is real. Positivity of \(G\) at negative \(y\), or anywhere away from the physical grid, has not been assumed.

\begin{proof}[Completion of Theorem~\ref{thm:free}]
Apply Lemma~\ref{lem:interpolation} to \eqref{eq:thermalrelation} with \(R(q)=0\). It gives \(s=0\), so \(T(q)=0\) at every physical momentum. Both \(\tr G(q)\) and \(\tr G(-q)\) are nonnegative, and hence vanish. The averaged Gram matrix has zero trace; averaging preserved the original trace. Equation~\eqref{eq:gradzero} makes every jump scalar. Its dissipator then vanishes, leaving \([K,\rho_\beta]=0\). At \(\beta>0\), the exponential is injective on the real spectrum of \(H\), so \([K,H]=0\).
\end{proof}
The proof is finite. It uses neither a thermodynamic limit nor continuation of a finite-grid equality to a continuum.

\begin{corollary}[Other gapped dimerizations]\label{cor:dimer}
Theorem~\ref{thm:free} also holds for fixed real alternating couplings \(J_0,J_1\ne0\) with \(|J_0|\ne|J_1|\).
\end{corollary}
Indeed \(y=J_0^2+J_1^2-2J_0J_1\cos q\) remains a nonconstant affine function of \(\cos q\) with positive distinct nodes, and the degree count is unchanged. Flat-band or gapless limits are not included in this corollary.

\subsection{A finite lower bound on population drift}
For the original couplings \((2,1)\), the proof gives a conservative quantitative certificate. Choose \(M=r+1\) distinct squared-energy nodes, put \(v(y)=(1,y,\ldots,y^a)^{\mathsf T}\), and define
\begin{equation}
B_0=\frac4\beta\sum_{k=0}^a
\frac{\alpha_kv(-\alpha_k)v(-\alpha_k)^{\mathsf T}}
{\prod_{j=1}^M(\alpha_k+y_j)}.
\label{eq:B0}
\end{equation}
The pole Vandermonde is nonsingular, so \(B_0\) is positive definite.
For the mean gradient mass
\[
g=\frac1n\sum_q\tr G(q),\qquad
V_{\max}^2=\sum_{m=0}^a9^{2m},
\]
the same interpolation calculation gives
\begin{equation}
\max_q|R(q)|
\ge\frac{\lambda_{\min}(B_0)}
{3V_{\max}^2\sum_j|w_j|}\,g .
\label{eq:drift}
\end{equation}
Appendix~\ref{app:drift} derives this bound and gives a finite positive-product replacement for \(\lambda_{\min}\). Its scale is population drift per mean graded-gradient mass, not a rate-independent mixing or state-distance obstruction.

\subsection{An exact bath below the threshold}\label{sec:control}
\begin{proposition}[Three-mode control]\label{prop:control}
For \(n=3\), \(r=2\), and \(0<\beta\le1/2\), nonzero range-two dissipation with a Hermitian coherent correction preserves \(\rho_{\beta,3,0}\).
\end{proposition}
\begin{proof}
The squared energies are \(1\) and \(7\). Set
\begin{align}
F_1&=\tanh(\beta/2),&
F_7&=\sqrt7\,\tanh(\beta\sqrt7/2),\nonumber\\
A&=(2F_7+4F_1)/9,&
B&=(2F_7-5F_1)/9 .
\label{eq:AB}
\end{align}
Both are positive because \(F_7/F_1>\sqrt7>5/2\). Moreover,
\(A+B=(4F_7-F_1)/9\le14\beta/9\le7/9<1\).
The explicit local jumps are
\begin{equation}
\begin{split}
L_j&=\sqrt{w_j}(\gamma_j+i\gamma_{j+1}),\\
M_j&=\sqrt{1-A-B}\,\gamma_j,\quad j=0,\ldots,5,\\
w_{2x}&=A,\quad w_{2x+1}=B .
\end{split}\label{eq:controljumps}
\end{equation}
Thus each jump, including those across the seam, is visibly supported on at most two consecutive Majoranas.

Let \(h_g\) be the one-particle matrix with alternating couplings \(A,B\), in place of \(2,1\). The jump coefficient covariance is \(I-h_g\). Set
\begin{equation}
\begin{gathered}
h_K=i[h,h_g]/F_7,\qquad D_K=-ih_K,\\
K_{\rm corr}=\frac i4\sum_{jk}(D_K)_{jk}\gamma_j\gamma_k .
\end{gathered}
\label{eq:Kcontrol}
\end{equation}
Define \(\Gamma_{jk}=(i/2)\Tr(\rho_\beta[\gamma_j,\gamma_k])\).
With \(\Sigma=\tanh(\beta h/2)\), the target covariance is \(\Gamma=i\Sigma\); this convention gives its drift as
\begin{equation}
\dot\Gamma=[h_K,\Sigma]+4i(h_g-\Sigma).
\label{eq:covcontrol}
\end{equation}
At \(q=0\), \(A-B=F_1\), so \(h_g=\Sigma\). At the other momenta, \((5/2)A+2B=F_7\) makes the component of \(h_g\) parallel to \(h\) agree with \(\Sigma\). Its remaining component anticommutes with \(h\). Since \(h^2=7I\) there, a double commutator in \eqref{eq:Kcontrol} cancels precisely the second term of \eqref{eq:covcontrol}. The covariance is stationary.

This constructed generator is quasi-free: its jumps are linear and its coherent operator is quadratic. Gaussian preservation~\cite{barthel2022} therefore makes covariance stationarity sufficient for stationarity of the Gaussian Gibbs state. The total coherent operator can be \(H_{3,0}+K_{\rm corr}\).
\end{proof}
This control excludes a universal replacement of \(n\ge2r\) by \(n\ge2r-1\). It does not determine the optimum threshold for every \(r\), and global positivity of a coefficient matrix would not, by itself, replace the explicit local factorization in \eqref{eq:controljumps}.

\section{Size-uniform interacting obstructions}\label{sec:uniform}
We now take the density interaction in \eqref{eq:H} to be nonzero. The target is no longer Gaussian, and the proof uses commuting energy witnesses instead of quasiparticle occupations.

\begin{theorem}[Short interacting intervals]\label{thm:uniform}
For the full-Fock Gibbs state of \eqref{eq:H}, exact stationarity under \eqref{eq:GKLS} forces every jump to be scalar in either of the following regimes:
\begin{align}
r=2:\quad& n\ge8,\quad 49/100\le\lambda\le1/2,\quad
0<\beta\le2^{-43};\label{eq:range2}\\
r=3:\quad& n\ge12,\quad \lambda=1/2,\quad
0<\beta\le2^{-78}.\label{eq:range3}
\end{align}
There are explicit Hermitian witnesses commuting with \(H\) for which
\begin{equation}
\Tr(W\Lgen(\rho_\beta))\ge
\begin{cases}
\beta^2S/10,&\text{in \eqref{eq:range2}},\\
\beta^3S/2000,&\text{in \eqref{eq:range3}}.
\end{cases}\label{eq:uniformdrift}
\end{equation}
\end{theorem}
The witnesses have global support, and their operator norms depend on \(n\). Dividing \eqref{eq:uniformdrift} by \(\norm W\) gives a trace-norm bound, but does not remove its size dependence. The endpoints \(2^{-43}\) and \(2^{-78}\) are conservative, extremely high-temperature sufficient bounds.

\subsection{Local response of an energy witness}
On a fixed interval, let \(B_a\) run over its nonidentity Hermitian Clifford monomials, orthonormal for \(\tau\). For \(W=W^\dagger\) commuting with \(H\), define
\begin{equation}
T_j(W,\beta)_{ab}
=\Tr\rho_\beta
\left[B_aWB_b-\tfrac12\{B_aB_b,W\}\right].
\label{eq:localresponse}
\end{equation}
This matrix is Hermitian. For \(L=c_0I+\sum_ac_aB_a\), the witness drift is \(c^\dagger T_jc\); the identity row and column vanish. Consequently a common bound \(T_j\succeq\eta I\) for all intervals gives \(\Tr(W\Lgen(\rho_\beta))\ge\eta S\), including complex and mixed-parity jumps.

Define thermal Appell coefficients by
\begin{equation}
\frac{e^{tH}}{\av{e^{tH}}}
=\sum_{k=0}^\infty t^kA_k(\beta,H).
\label{eq:appell}
\end{equation}
The leading coefficient of \(A_k\) as a polynomial in \(H\) is \(1/k!\). For \(X=H-\av H I\), the first three are
\[
\begin{gathered}
A_1=X,\qquad A_2=(X^2-\av{X^2}I)/2,\\
A_3=(X^3-3\av{X^2}X-\av{X^3}I)/6.
\end{gathered}
\]
Their apparently global moments admit the exact local response identity
\begin{equation}
T_j\!\left(\frac{e^{tH}}{\av{e^{tH}}},\beta\right)_{ab}
=\left\langle
(e^{-t\ad_H}B_a)B_b-B_aB_b
\right\rangle_{\beta-t}.
\label{eq:localize}
\end{equation}
It follows by cyclicity and
\(\rho_\beta e^{tH}/\av{e^{tH}}=\rho_{\beta-t}\).
If \(f_m(s)=\langle(\ad_H^m B_a)B_b\rangle_s\), coefficient extraction gives
\begin{equation}
T_j(A_k,\beta)_{ab}
=(-1)^k\sum_{m=1}^k
\frac{f_m^{(k-m)}(\beta)}{m!(k-m)!}.
\label{eq:localcoeff}
\end{equation}
This converts the uniform estimate into a question about a finite number of local commutators and thermal derivatives.

\subsection{Explicit witnesses and the uniform remainder}
For \eqref{eq:range2}, use
\begin{equation}
W_{\beta,\lambda}=(c_1-\beta)A_1+(c_2+\beta d_2)A_2+A_3,
\label{eq:W2}
\end{equation}
where
\[
c_1=\frac{8\lambda^2+9}{12},\;
c_2=-\frac{32\lambda^2+3}{24\lambda},\;
d_2=\frac{-404\lambda^2+48\lambda+9}{96\lambda^2}.
\]
Its two interval types have positive leading blocks, with the on-site bilinear direction appearing at order \(\beta^2\) and the other directions at order \(\beta\).

For \eqref{eq:range3}, use
\begin{equation}
W_\beta=\sum_{k=1}^6(C_k+\beta D_k+\beta^2E_k)A_k,
\label{eq:W3}
\end{equation}
with the rational vectors listed in Appendix~\ref{app:uniform}. Six local directions enter at order \(\beta\), while the on-site bilinear direction enters at order \(\beta^3\). Rescaling those directions separately gives two positive leading \(7\times7\) matrices. Exact \(LDL^\dagger\) factors certify a floor \(I/1000\).

Here is why finite coefficient calculations control all stated sizes. Group the Hamiltonian into the even CAR interactions
\[
\Phi_{\{x\}}=Z_x,\qquad
\Phi_{\{x,x+1\}}=\tfrac i2\gamma_{2x+1}\gamma_{2x+2}
+\lambda Z_xZ_{x+1}.
\]
Each term has norm at most one in the coupling range. A nonzero nested commutator must meet its preceding support; every added edge enlarges the connected anchor by at most one cell. In a normalized thermal coefficient, interaction components disconnected from that anchor cancel between numerator and partition function. For an interval on at most two cells, a coefficient of energy degree \(k\) and thermal order \(p\) has a connected hull on at most \(2+k+p\) cells. The retained coefficients cannot wind for \(n\ge8\) in the range-two proof or \(n\ge12\) in the range-three proof.

The analytic remainder uses the interaction-support expansion of Nguyen and Fern\'andez~\cite{nguyen2023}, Corollary~6.6 and its positive-series proof. Its use here requires an explicit even-CAR adaptation. Even operators on disjoint CAR supports commute, and the \emph{full normalized Fock trace} factorizes on disjoint support components. This follows directly by expanding in Majorana monomials: a nonidentity monomial on one disjoint component cannot be canceled by a monomial on another. These are the factorization and norm properties required by the finite-volume expansion; the ensuing estimates depend on support intersections. A trace in one fixed global parity sector does not have the same factorization and is excluded.

Assign weight \(1/10\) to each grouped interaction. A cell meets at most three interactions and an edge meets at most four others. On the complex disc \(|s|\le1/32\), the activity is at most \(1/31\), while the sufficient convergence criterion is larger than
\[
\frac{1/10}{e^{3/5}(11/10)^4}>\frac1{30}.
\]
The positive majorizing series therefore supplies analyticity and
\begin{equation}
|\langle O\rangle_s|
\le\norm O\,e^{3\ell/10}(11/10)^{3\ell}
<2^\ell\norm O
\label{eq:clusterbound}
\end{equation}
for even \(O\) on at most \(\ell\) cells. Cross-parity responses vanish. The remaining nested-commutator products in \eqref{eq:localcoeff} are even.

Cauchy bounds on \(|\beta|\le1/64\), together with the exact leading coefficients, now give \eqref{eq:uniformdrift}. Appendix~\ref{app:uniform} spells out the coefficients, positivity margins and tails, so the conclusion does not depend on numerical extrapolation. Strict positivity forces \(S=0\), and stationarity then gives \([K,H]=0\).

These Hamiltonians lie beyond a locally dressed free orbit. For the indicated sizes, direct trace counting gives
\(\tau(H_{n,\lambda}^3)=6n\lambda\ne0\).
A centered quadratic fermion Hamiltonian has a spectrum symmetric about zero and vanishing odd spectral moments. The nonzero third moment therefore excludes unitary equivalence to a centered quadratic Hamiltonian.

\section{The optimal defect for an interacting six-mode ring}\label{sec:optimal}
Fix \(H=H_{6,1/2}\), with all \(64\) Fock states, and allow range-four jumps. The complete local algebra now has fifteen traceless Clifford directions, including the cubic and quartic ones. Define
\begin{equation}
\delta_*(\beta)
=\inf_{\substack{S=1,\ K=K^\dagger\\
L_\alpha\ {\rm of\ range}\ \le4}}
\norm{-i[K,\rho_\beta]+\D(\rho_\beta)}_1 .
\label{eq:delta}
\end{equation}
No temperature regularity of the admissible baths is assumed.

\begin{theorem}[Optimal sixth-order defect]\label{thm:optimal}
For the model and optimization problem above,
\begin{equation}
\begin{gathered}
\frac{\beta^6}{3\,750\,000\,000}
\le\delta_*(\beta)\le51\,000\,\beta^6,\\
0<\beta\le2^{-70}.
\end{gathered}
\label{eq:optbounds}
\end{equation}
The upper construction is valid on \(0<\beta\le1/256\).
Thus \(\delta_*(\beta)=\Theta(\beta^6)\) as \(\beta\downarrow0\).
\end{theorem}
The exponent is sharp. The prefactors are not, and the common interval is very small. This theorem concerns one fixed six-mode Hamiltonian and does not imply a statement for arbitrary interacting sizes or other couplings.

The proof pairs two certificates. A commuting energy witness gives a lower bound for every admissible bath. An explicitly positive local covariance gives an upper bound by cancelling the full pinched drift through total order five. Bounds on the true exponential, together with coherent repair and strength normalization, turn those cancellations into an order-six defect. The following coordinates make both certificates exact and reproducible.

\subsection{Coordinates for the complete local noise cone}
For an interval starting at \(j\), let \(c\) range over the nonempty subsets of \(\{0,1,2,3\}\), ordered by cardinality and then lexicographically. Use the Hermitian unitaries
\begin{equation}
F_{j,c}
=i^{|c|(|c|-1)/2}\prod_{a\in c}^{\rm ascending}\gamma_{j+a}.
\label{eq:Fbasis}
\end{equation}
They form an orthonormal traceless basis for \(\tau=\Tr/64\).
Parity splits the fifteen coordinates into seven even and eight odd ones.

For the constructive side, take two interval-start types \(s=0,1\), repeated at six cell translations, with PSD coefficient matrices \(Q_s\). The dissipator is
\begin{equation}
\begin{split}
\D_Q(X)=\sum_{\substack{s=0,1\\ x=0,\ldots,5\\ a,b}}
(Q_s)_{ab}\bigl[
&F_{2x+s,a}XF_{2x+s,b}\\
&-\tfrac12\{F_{2x+s,b}F_{2x+s,a},X\}\bigr].
\end{split}\label{eq:DQ}
\end{equation}
Let \(Q=Q_0\oplus Q_1\), with each block parity diagonal. There are \(2(7^2+8^2)=226\) real covariance coordinates, and
\begin{equation}
S=6\tr Q.
\label{eq:massQ}
\end{equation}
For an imaginary off-diagonal coordinate \(q\), the convention is \(Q_{ab}=iq\), \(Q_{ba}=-iq\), \(a<b\).

For the finite group \(\mathcal U\) generated by cell translation and parity, replace each original jump by the copies \(|\mathcal U|^{-1/2}UL_\alpha U^\dagger\), \(U\in\mathcal U\). This averages the dissipator and preserves interval support and \(S\). Since \(H\) and the energy witness are invariant, their witness drift is unchanged. Parity averaging removes cross-parity covariance blocks. For the upper bound, a bath in this symmetric subclass suffices; the lower bound therefore still applies to the full heterogeneous and mixed-parity class.

\subsection{A universal lower certificate}
The certificate uses a Hermitian energy witness
\begin{equation}
W_E(\beta)=\sum_{q=0}^5\beta^q W_q,\qquad
W_q=f_q(2H),\qquad \deg f_q\le40 .
\label{eq:WE}
\end{equation}
All coefficients are exact rationals; their equality to the raw Majorana witness is part of the supplied finite evidence. The arrays in the companion define the \(f_q\), rather than rounded numerical fits.

Define the unnormalized \(30\times30\) dual response \(F(\beta)\) by
\begin{equation}
\tau\!\left(W_E(\beta)\D_Q(e^{-\beta H})\right)
=\tr(F(\beta)Q).
\label{eq:dualF}
\end{equation}
For \(t=\sqrt\beta\), put
\begin{equation}
\begin{gathered}
B(t)=t^{-12}D(t)F(t^2)D(t),\\
D(t)=\diag(t^{w_a}),\quad w_a\in\{0,1,2\}.
\end{gathered}
\label{eq:rescaling}
\end{equation}
The weights are zero on three on-site \(Z\) coordinates, one on eight single-Majorana coordinates, and two on the other nineteen coordinates across both start types.

The exact coefficient data and conventional tail bounds establish
\begin{equation}
B(t)\succeq\frac{I}{4\cdot10^{10}},
\qquad 0<t\le2^{-35}.
\label{eq:Bfloor}
\end{equation}
The proof has three distinct parts, detailed in Appendix~\ref{app:lower}. First, all apparent negative Laurent powers cancel and the finite response through total thermal order nine produces
\(B_{\rm fin}(t)=\sum_{p=0}^{10}C_pt^p\).
Second, exact positive pivots certify \(C_0\succeq10^{-10}I\) and an affine endpoint floor for \(C_0+2^{-35}C_1\). Third, all finite terms \(C_2,\ldots,C_{10}\) and the true exponential remainder are bounded. Keeping \(C_7,\ldots,C_{10}\) is necessary; the selected finite Lean transport to \(C_0,\ldots,C_6\) alone does not supply this analytic step.

On \(0<\beta\le2^{-70}\), the same coefficients give
\begin{equation}
\norm{W_E(\beta)}\le1/128,\qquad
z_\beta:=\tau(e^{-\beta H})\le2.
\label{eq:normalizations}
\end{equation}
Unscaling \eqref{eq:Bfloor} yields
\(F(\beta)\succeq\beta^6I/(4\cdot10^{10})\).
Using \eqref{eq:witness}, \eqref{eq:dualF}, \eqref{eq:massQ} and trace duality gives, for every allowed bath,
\begin{equation}
\begin{split}
\norm{\Lgen(\rho_\beta)}_1
&\ge\frac{\beta^6 S}
{(4\cdot10^{10})\,6\,2\,(1/128)}
\\
&=\frac{\beta^6S}{3\,750\,000\,000}.
\end{split}
\label{eq:lower}
\end{equation}
The reduction to \(Q\) in this argument represents an arbitrary bath through its averaged response; it does not impose periodicity on the physical noise.

\subsection{An actual positive covariance attaining order six}
For each start type and parity, the companion gives constant Hermitian matrices \(P_{s,p}\) and \(R_{s,p}\) with entries in \(\mathbb Q(i)\), and polynomial column matrices \(V_{P,s,p}(\beta)\), \(V_{R,s,p}(\beta)\). Set
\begin{equation}
\begin{split}
Q_{s,p}(\beta)
={}&V_{P,s,p}(\beta)P_{s,p}V_{P,s,p}(\beta)^\dagger\\
&+\beta V_{R,s,p}(\beta)R_{s,p}V_{R,s,p}(\beta)^\dagger .
\end{split}\label{eq:Gramconstruct}
\end{equation}
Columns are of the form \(\beta^d v\) for an explicitly listed integer vector \(v\). The four \(P\) dimensions are \(18,22,18,22\), and the four \(R\) dimensions are \(14,16,12,14\). Exact Hermitian elimination certifies every one of the eight floors
\begin{equation}
P_{s,p}\succeq10^{-6}I,\qquad R_{s,p}\succeq10^{-6}I .
\label{eq:Gramfloor}
\end{equation}
Every physical coordinate occurs as a degree-two column in its \(V_P\), so
\begin{equation}
Q(\beta)\succeq10^{-6}\beta^4I_{30}
\quad(\beta\ge0).
\label{eq:Qfloor}
\end{equation}
The covariance is therefore strictly positive for every \(\beta>0\). A square-root factorization of the constant matrices in \eqref{eq:Gramconstruct} gives actual jump coefficient vectors supported in their original intervals. The possible factor \(\sqrt\beta\) in a jump is allowed; no analyticity of an individual factor is required.

The resulting covariance is a polynomial
\(Q(\beta)=\sum_{\ell=0}^6\beta^\ell Q_\ell\).
At zero its only nonzero diagonal entries lie on the three on-site dephasing coordinates and \(\tr Q_0=1\). Every trace coefficient is nonnegative, and exact evaluation at \(1/256\) gives
\begin{equation}
1\le\tr Q(\beta)<2,\qquad
6\le S(\beta)<12
\quad(0\le\beta\le1/256).
\label{eq:Qmass}
\end{equation}
Thus normalization \(\widehat Q=Q/S(\beta)\) leaves positive noise mass fixed at one and retains
\(\widehat Q\succeq\beta^4I_{30}/12\,000\,000\).

\begin{figure*}[t]
\centering\includegraphics[width=0.98\textwidth]{figures/sixth_order_certificate.pdf}
\caption{Two parts of the fixed six-mode certificate, at $\lambda=1/2$ and range four. Left: for the constructed unnormalized covariance, the full pinched response has zero coefficients at total orders $0,\ldots,5$ and a nonzero sixth-order coefficient; $62$ of $64$ pairings are nonzero in the supplied commutant basis. Right: after optimizing at strength $S=1$, the normalized defect lies in the displayed analytic interval for $0<\beta\le2^{-70}$. These are exact cancellation facts and sufficient bounds, not measured residuals or sharp prefactors.}\label{fig:sixth}
\end{figure*}

\subsection{Matching all relevant degenerate blocks}
Let \(\mathcal A\) be the real space of Hermitian, parity-even, cell-translation-invariant operators. For this literal Hamiltonian, exact algebra gives
\begin{equation}
\dim\mathcal A=344,\qquad
\rank(i[H,\cdot]|_{\mathcal A})=280.
\label{eq:commdimension}
\end{equation}
Hence \(\mathcal A\cap\{H\}'\) has dimension \(64\). This is the complete commutant \emph{within the invariant space relevant to the constructed drift}; it is not an assertion that the commutant on all \(64\times64\) matrices has dimension \(64\).

Choose the supplied exact basis \(U_0,\ldots,U_{63}\) of that space, let \(\D_j\) be the dissipative map for covariance coordinate \(j\), and define
\begin{equation}
(M_k)_{aj}
=\tau\!\left(U_a\D_j\bigl((-H)^k/k!\bigr)\right).
\label{eq:Mmaps}
\end{equation}
With \(q_\ell\in\R^{226}\) the coordinates of \(Q_\ell\), the positive construction satisfies the \(384\) rational equations
\begin{equation}
\sum_{\ell=0}^kM_{k-\ell}q_\ell=0,
\qquad k=0,\ldots,5.
\label{eq:matching}
\end{equation}
To see their full-density meaning, set
\[
X_k=\sum_{\ell=0}^k
\D_{q_\ell}\bigl((-H)^{k-\ell}/(k-\ell)!\bigr).
\]
Each \(X_k\) belongs to \(\mathcal A\). Pinching commutes with these symmetries, so \(\PH X_k\in\mathcal A\cap\{H\}'\).
Equation~\eqref{eq:matching} makes \(X_k\) orthogonal to every vector in this commutant. Since pinching is its orthogonal projection, \(\PH X_k=0\).
All coefficients below order six in
\(\PH\D_{Q(\beta)}(e^{-\beta H})\) therefore vanish.

At order six the response is nonzero: \(62\) of the \(64\) pairings in the supplied commutant basis are nonzero. The count depends on that basis; Appendix~\ref{app:files} records an exact component for replay. This failure control prevents interpreting the construction as an exact Gibbs bath. Energy-moment matching alone would not establish the cancellations in \eqref{eq:matching}.

\subsection{The true exponential bound}
Every basis monomial has norm one. A covariance coordinate repeats at six translations; its induced trace-norm bound is at most \(12\) for a diagonal direction and \(24\) for either off-diagonal direction. Thus
\begin{equation}
\norm{\D_q(X)}_1\le24\norm q_{\ell^1}\norm X_1 .
\label{eq:coordinatebound}
\end{equation}
Put \(L_\ell=\norm{q_\ell}_{\ell^1}\). The exact rational data certify
\begin{equation}
\mathcal B=\sum_{\ell=0}^6
L_\ell\frac{12^{6-\ell}}{(6-\ell)!},
\qquad 8\mathcal B<51\,000 .
\label{eq:Btail}
\end{equation}
For orientation only, \(\mathcal B\approx6297.76534\);
the inequality uses exact rational values.

The elementary bound \(\norm H\le12\) gives
\begin{equation}
\left\|e^{-\beta H}-\sum_{j=0}^{m-1}
\frac{(-\beta H)^j}{j!}\right\|_1
\le64e^{12\beta}\frac{(12\beta)^m}{m!}.
\label{eq:exprem}
\end{equation}
For each \(\ell\le5\), subtract the exponential polynomial through degree \(5-\ell\). \emph{After summing over \(\ell\)}, the removed terms are exactly the total-order coefficients \(X_0,\ldots,X_5\), whose pinches vanish by \eqref{eq:matching}. The separate covariance-degree contributions need not vanish. For \(\ell=6\), use the full exponential bound. Equations~\eqref{eq:coordinatebound}--\eqref{eq:exprem} give
\[
\norm{\PH\D_{Q(\beta)}(e^{-\beta H})}_1
\le64\cdot24e^{12\beta}\mathcal B\,\beta^6 .
\]
Since \(Z_\beta\ge64e^{-12\beta}\), coherent repair \eqref{eq:repair} leaves a defect at most
\(24e^{24\beta}\mathcal B\beta^6\).
On \(0<\beta\le1/256\),
\(e^{24\beta}\le(1-24\beta)^{-1}\le32/29<2\).
Dividing both \(Q\) and \(K\) by \(S(\beta)\ge6\) proves the upper bound \(8\mathcal B\beta^6<51000\beta^6\).
Combining it with \eqref{eq:lower} proves Theorem~\ref{thm:optimal}.

\subsection{A restriction on asymptotically optimal noise}
The weighted form of \eqref{eq:Bfloor} gives a further useful interpretation. In the symmetry-averaged covariance, let \(S_j\) be six times the diagonal mass in weight group \(j\). The same normalization as in \eqref{eq:lower} gives
\begin{equation}
\norm{\Lgen(\rho_\beta)}_1
\ge\frac{\beta^6S_0+\beta^5S_1+\beta^4S_2}
{3\,750\,000\,000}.
\label{eq:weighted}
\end{equation}
Thus any fixed-mass family with defect \(O(\beta^6)\) must have
\(S_1=O(\beta)\) and \(S_2=O(\beta^2)\).
This necessary condition permits higher-order growth into directions absent at \(\beta=0\), precisely as in \eqref{eq:Gramconstruct}. It does not justify freezing all covariance entries outside the limiting face.

\begin{table}[ht]
\centering\small
\caption{Necessary noise-mass scaling for a fixed-strength family with defect $O(\beta^6)$, after symmetry averaging. These constraints follow from \eqref{eq:weighted}; they do not specify a unique optimal covariance.}\label{tab:weights}
\begin{tabularx}{\columnwidth}{@{}c X c@{}}
\toprule
Weight & Local coordinate group & Necessary mass\\
\midrule
0 & Three on-site $Z$ coordinates & $S_0=O(1)$\\
1 & Eight single-Majorana coordinates & $S_1=O(\beta)$\\
2 & Other nineteen coordinates & $S_2=O(\beta^2)$\\
\bottomrule
\end{tabularx}
\end{table}

\section{Interpretation and remaining boundaries}\label{sec:discussion}
The free theorem supplies a statement uniform in temperature with a support threshold growing linearly in ring size. The interacting results supply explicit high-temperature statements for restricted supports and, in one finite case, the optimal exponent of an approximation problem. They do not establish an all-temperature extensive-support theorem for the interacting family.

The six-mode exponent has a useful interpretation. At \(\beta=0\), Hermitian local dephasing preserves the maximally mixed state. The constructed order-six family approaches a dephasing face and acquires additional noise directions at higher orders. Freezing the support of its limiting covariance would remove this construction. The lower witness imposes weighted restrictions on the mass outside that face, while the complete-commutant equations determine which cancellations are physically relevant.

Exact support is also essential. Quasilocal tails can carry the corrections omitted by a strict interval cutoff, and allowing nonzero target error changes the problem~\cite{chen2025,hahn2026,ding2026}. Our defect is the instantaneous drift of the Gibbs state under a generator, not the distance between its eventual steady state and the Gibbs state. Converting one quantity into the other requires additional dynamical information, such as an appropriate inverse or mixing estimate. None is established here.

Several worthwhile branches are retained in the companion's deferred-findings note: the locally unitarily free extension; finite interacting exact-bath controls and additional exclusion points; restrictions on low-degree energy witnesses; and positive local covariances that pass a finite list of energy-moment tests without being stationary. These results explain methodological boundaries but are not additional universal physical obstructions. The related bounded-support conserved-density branch must also be compared closely with the classification of Sanatani, Chiba and Shiraishi~\cite{yamaguchi2024}, retaining the CAR boundary qualification.

The leading open questions are sharpness of the free threshold beyond the displayed control, the behavior of the finite optimum away from \(\lambda=1/2\), and whether an interacting support bound can grow with \(n\). They require new science. The conservative temperature windows in this paper are not estimates of optimal physical thresholds.

\balance
\section{Proof evidence and formal verification}\label{sec:verification}
The free theorem has a conventional analytic proof. The uniform interacting results combine exact local coefficients with connected-support and even-CAR high-temperature arguments. The finite optimum combines rational matrix certificates with bounds on the true Gibbs exponential. Appendix~\ref{app:files} identifies the exact objects and replay programs.

\begin{table}[ht]
\centering\small
\caption{Scope of the supplied accepted Lean evidence. Conventional proofs and exact computational certificates support the mathematical statements beyond this formal endpoint.}\label{tab:formal}
\begin{tabularx}{\columnwidth}{@{}p{0.29\columnwidth}X@{}}
\toprule
Result & Accepted formal coverage\\
\midrule
Free support theorem & Not included.\\
Uniform interacting bounds & Not included.\\
Six-mode lower bound & Literal model, supported-bath interface, same witness and finite response, rescaling identities, and the complex leading floor. The positive-temperature analytic assembly is not included.\\
Six-mode upper construction & Two later sources cover normalization and the actual polynomial-column frame bound. Full Gram positivity and the upper theorem are not included.\\
\bottomrule
\end{tabularx}
\end{table}

The formal evidence consists of supplied historical acceptance records; no new Lean compilation accompanies this manuscript revision. The companion preserves the complete accepted sources, separate supplement, dependency qualifications and unsuccessful pilot record. The pilot added no accepted coverage. A formalization boundary is distinct from a missing mathematical argument.

\section{Authorship and availability}\label{sec:methods}
Mark Gladden directed the AbPh research and manuscript workflow through EQP AI, independent research laboratory. OpenAI models contributed substantively to hypotheses, derivations, proof drafts, code, literature comparison, criticism, formalization and manuscript preparation. The AI scientific reviews and computational cross-checks are internal verification controls, not external human peer review. The author is responsible for the article. Contributions to individual derivations and complete compute totals are not inferred beyond the supplied record.

The companion contains editable source, figures, exact certificates, replay programs, current verification receipts and a source/version index. The original research archive preserves the full lineage. A versioned public code/data deposit remains to be arranged before submission. Important historical CAR papers by Davies, Evans, and Bahn, Ko and Park~\cite{davies1977,evans1980,bahn2003} could not be read in full; the index records the access limits, without a proof-level priority claim. We acknowledge the cited researchers and the Lean and mathlib contributors; citation implies neither participation nor endorsement.

\clearpage
\onecolumn
\appendix

\section{A finite population-drift certificate}\label{app:drift}
We return to the original free couplings \(J_0=2,J_1=1\).
Use the notation of Section~\ref{sec:free}, with \(n\ge2r\),
\(a=\lfloor(r-1)/2\rfloor\), \(b=\lfloor r/2\rfloor\), and
\(M=r+1\) distinct squared-energy nodes. The matrices below concern the
parity- and cell-averaged gradient Gram matrix; these averages preserve the
occupation drifts used in the bound.

Write \(s(y)=c^{\mathsf T}v(y)\), where
\(v(y)=(1,y,\ldots,y^a)^{\mathsf T}\), and retain
\(\Omega(z)=\prod_{j=1}^M(z-y_j)\),
\(w_j=1/\Omega'(y_j)\), and the poles \(\alpha_k\) in
\eqref{eq:poles}. For a bath that need not be stationary, set
\begin{equation}
\delta_j=F_\beta(y_j)s(y_j)-p(y_j),\qquad
R_{\max}=\max_q|R(q)| .
\label{eq:appdriftresidual}
\end{equation}
Because \(\deg(sp)\le M-2\), the polynomial part is still annihilated
by the barycentric weights. The positive-pole identity therefore gives
\begin{equation}
\begin{split}
\left|\sum_jw_js(y_j)\delta_j\right|
&=\frac4\beta\sum_{k=0}^\infty
\frac{\alpha_k s(-\alpha_k)^2}
{\prod_j(\alpha_k+y_j)}\\
&\ge c^{\mathsf T}B_0c,
\end{split}\label{eq:appdriftpositive}
\end{equation}
where \(B_0\) is the finite matrix in \eqref{eq:B0}. Its positivity
uses only the first \(a+1\) poles: the corresponding vectors
\(v(-\alpha_k)\) form a nonsingular Vandermonde matrix, and every
weight is strictly positive.

The physical energies obey \(1\le y\le9\) and
\(\epsilon\le3\). Hence \eqref{eq:thermalrelation} and
Cauchy--Schwarz give
\begin{equation}
\begin{gathered}
|\delta_j|\le3R_{\max},\qquad
|s(y_j)|\le V_{\max}\norm{c}_2,\\
g=\frac1n\sum_qs(y_q)\le V_{\max}\norm{c}_2,
\qquad V_{\max}^2=\sum_{m=0}^a9^{2m} .
\end{gathered}\label{eq:appdriftnorms}
\end{equation}
If \(c\ne0\), combining these inequalities yields
\[
\lambda_{\min}(B_0)\norm{c}_2^2
\le3R_{\max}V_{\max}\norm{c}_2\sum_j|w_j|.
\]
Canceling one factor of \(\norm{c}_2\), and then using the bound on
\(g\), proves \eqref{eq:drift}. If \(c=0\), then \(g=0\) and the
same bound is immediate.

A finite expression avoids computing a smallest eigenvalue. Define
\begin{equation}
\eta_k=\frac{4\alpha_k}
{\beta\prod_{j=1}^M(\alpha_k+y_j)},\qquad k=0,\ldots,a .
\label{eq:appdrifteta}
\end{equation}
The determinant and trace are
\begin{align}
\det B_0
&=\left(\prod_{k=0}^a\eta_k\right)
\prod_{0\le k<\ell\le a}(\alpha_\ell-\alpha_k)^2,
\label{eq:appdriftdet}\\
\tr B_0
&=\sum_{k=0}^a\eta_k\sum_{m=0}^a\alpha_k^{2m}.
\label{eq:appdrifttrace}
\end{align}
For a positive \((a+1)\times(a+1)\) matrix, the product of the other
\(a\) eigenvalues is at most \((\tr B_0)^a\). Thus
\begin{equation}
\lambda_{\min}(B_0)\ge
\frac{\det B_0}{(\tr B_0)^a}>0 .
\label{eq:appdriftfinite}
\end{equation}
When \(a=0\), the denominator is one. Equations
\eqref{eq:appdriftdet}--\eqref{eq:appdriftfinite} are explicit finite
positive products at any chosen admissible nodes and any finite
\(\beta>0\). They are conservative certificates, without a claim that
this node choice or this eigenvalue estimate is optimal. The mass \(g\)
is a thermal graded-gradient normalization; the estimate is not independent
of the total noise strength.

\section{Certificates for the uniform interacting bounds}\label{app:uniform}
This appendix supplies the finite coefficients and the analytic tail
estimates used in Theorem~\ref{thm:uniform}. We keep the full normalized
Fock trace \(\tau\) and the complete complex interval algebras. The
finite coefficient calculations and their extension to all indicated sizes
are distinct from the bound on the remaining infinite series.

\begin{figure}[ht]
\centering\includegraphics[width=0.94\textwidth]{figures/proof_intervals.pdf}
\caption{Sufficient inverse-temperature domains retained in Table~\ref{tab:regimes}, with the physical cases kept separate. Range two requires $n\ge8$ and $49/100\le\lambda\le1/2$; range three requires $n\ge12$ and $\lambda=1/2$; the range-four statements concern only the specified six-mode model at $\lambda=1/2$. Leftward arrows continue toward $\beta\downarrow0$, the high-temperature limit, rather than ending at a lower cutoff. Endpoints are sufficient proof bounds, not estimated optimal physical thresholds.}\label{fig:intervals}
\end{figure}

\subsection{Exact coefficient calculation}
The local identity \eqref{eq:localcoeff} gives a direct finite recipe.
For fixed basis indices \(a,b\), put
\begin{equation}
\begin{split}
z_\ell&=\frac{(-1)^\ell}{\ell!}\tau(H^\ell),\\
n_{m,\ell}&=\frac{(-1)^\ell}{\ell!}
\tau\!\left(H^\ell(\ad_H^mB_a)B_b\right).
\end{split}\label{eq:appjetdata}
\end{equation}
Here \(z_0=1\). If
\(f_m(s)=\sum_{q\ge0}f_{m,q}s^q\), division by the partition
function gives the recurrence
\begin{equation}
f_{m,0}=n_{m,0},\qquad
f_{m,q}=n_{m,q}-\sum_{\ell=1}^qz_\ell f_{m,q-\ell}.
\label{eq:appjetrecurrence}
\end{equation}
Consequently,
\begin{equation}
[\beta^p]T_j(A_k,\beta)_{ab}
=(-1)^k\sum_{m=1}^k
\frac{(p+k-m)!}{p!\,m!\,(k-m)!}\,
 f_{m,p+k-m}.
\label{eq:appjetformula}
\end{equation}
Every product reduces using the CAR relations, and \(\tau\) selects
its identity coefficient. These are exact rational-complex calculations at
rational \(\lambda\). Each coefficient of \(T_j(A_k,\beta)\)
at order \(p\) has degree at most \(p+k\) in \(\lambda\).
In particular, six exact coupling values determine all the
range-two coefficient polynomials used below, whose degree is at most
five. The companion supplies the coefficient arrays and their replay
programs; no floating-point rank or eigenvalue is used as a positivity
certificate.

For size independence, assign a separate formal variable to each grouped
interaction in Section~\ref{sec:uniform}. An interaction component disjoint
from the observable anchor cancels between numerator and partition
function: disjoint even interactions commute, and their full-Fock normalized
traces factor. A term in \eqref{eq:appjetformula} contains \(m\)
commutators and \(p+k-m\) further thermal insertions. Starting from at
most two cells, its connected hull contains at most
\(2+p+k\) cells. The range-two calculation needs at most seven, and
the range-three calculation at most eleven. Such a hull cannot wind around
a ring of \(n\ge8\) or \(n\ge12\), respectively. Its algebra,
directed CAR signs and normalized trace agree with the nonwinding chain
calculation. Cell translation leaves two interval-start types, including
intervals crossing the coordinate seam. This is the reason a reference-ring
calculation applies at all the sizes stated in the theorem.

\subsection{Range two: leading blocks and a coupling interval}
Use the basis
\(B=(\gamma_j,\gamma_{j+1},i\gamma_j\gamma_{j+1})\)
and the witness \eqref{eq:W2}. Let \(\sigma=j\bmod2\), and
write its response as \(T^{(2)}_\sigma\). Introduce
\begin{align}
d_\lambda&=\frac{8\lambda^4+30\lambda^2-3}{6},\nonumber\\
o_\lambda&=-\frac{384\lambda^4-476\lambda^2+27}{96\lambda}-1,
\label{eq:apprange2constants}\\
e_\lambda&=-\frac{128\lambda^4-212\lambda^2+15}{48\lambda}-1.
\nonumber
\end{align}
The first two basis vectors are odd and the third is even, so the cross
blocks vanish identically. The constant coefficient of the entire matrix
vanishes. The remaining leading blocks are
\begin{align}
T^{(2)}_{0,\mathrm{odd}}
 &=\beta d_\lambda I_2+O(\beta^2),\nonumber\\
T^{(2)}_{0,\mathrm{even}}
 &=\beta^2 e_\lambda+O(\beta^3),\label{eq:apprange2blocks}\\
T^{(2)}_{1,\mathrm{odd}}
 &=\beta\begin{pmatrix}d_\lambda&i o_\lambda\\
 -i o_\lambda&d_\lambda\end{pmatrix}+O(\beta^2),\nonumber\\
T^{(2)}_{1,\mathrm{even}}
 &=\beta d_\lambda+O(\beta^2).\nonumber
\end{align}
The linear term of the on-site even direction is exactly zero. At
\(\lambda=1/2\), the three constants are
\((d_\lambda,o_\lambda,e_\lambda)=(5/6,5/12,1/4)\).

Here is one explicit interval certificate. Set
\(u=100\lambda-49\in[0,1]\) and define
\begin{equation}
\begin{split}
p_1&=12(d_\lambda-3/4),\\
p_2&=96\lambda o_\lambda,\\
p_3&=96\lambda(5/12-o_\lambda),\\
p_4&=240\lambda(e_\lambda-1/5).
\end{split}\label{eq:apprange2polynomials}
\end{equation}
Each is a polynomial of degree at most four. Table~\ref{tab:bernstein2}
gives its coefficients in the basis
\(\binom4k u^k(1-u)^{4-k}\), \(k=0,\ldots,4\).
All coefficients are nonnegative, and the denominators in
\eqref{eq:apprange2polynomials} are positive on the coupling interval.
It follows that
\begin{equation}
\begin{gathered}
d_\lambda\ge\tfrac34,\qquad
0\le o_\lambda\le\tfrac5{12},\qquad
e_\lambda\ge\tfrac15,\\
d_\lambda-|o_\lambda|\ge\tfrac13 .
\end{gathered}\label{eq:apprange2margins}
\end{equation}
The scalar witness coefficients also obey
\(0<c_1\le11/12\), \(|c_2|\le11/12\), and
\(|d_2|\le3\) throughout \([49/100,1/2]\).

\begin{table*}[t]
\centering\small
\caption{Exact degree-four Bernstein coefficients of the polynomials in
\eqref{eq:apprange2polynomials}, after \(\lambda=(49+u)/100\).
Their nonnegativity certifies the leading range-two margins on the full
coupling interval.}
\label{tab:bernstein2}
\begin{tabular}{@{}c c c c c c@{}}
\toprule
 & \(k=0\) & \(k=1\) & \(k=2\) & \(k=3\) & \(k=4\)\\
\midrule
\(p_1\)&\(2052301/6250000\)&\(30887/62500\)&\(3307/5000\)&\(83/100\)&\(1\)\\
\(p_2\)&\(28298069/1562500\)&\(2323149/125000\)&\(2287/120\)&\(1953/100\)&\(20\)\\
\(p_3\)&\(2326931/1562500\)&\(139351/125000\)&\(89/120\)&\(37/100\)&\(0\)\\
\(p_4\)&\(466023/312500\)&\(65383/25000\)&\(449/120\)&\(487/100\)&\(6\)\\
\bottomrule
\end{tabular}
\end{table*}

\subsection{Range three: the complete singular leading form}
In the zero-based order used here, the seven traceless basis vectors are
\begin{equation}
\begin{split}
B=(&\gamma_j,\gamma_{j+1},\gamma_{j+2},
 i\gamma_j\gamma_{j+1},i\gamma_j\gamma_{j+2},\\
 &i\gamma_{j+1}\gamma_{j+2},
 -i\gamma_j\gamma_{j+1}\gamma_{j+2}).
\end{split}\label{eq:apprange3basis}
\end{equation}
At \(\lambda=1/2\), the coefficient vectors in \eqref{eq:W3} are
\begin{equation}
\begin{split}
C={}&\left(\frac{31}{360},-\frac{467}{1080},\frac{167}{150},
 -\frac{677}{450},1,-\frac25\right),\\
D={}&\left(-\frac{1169}{1200},-\frac{2767}{3600},
 -\frac{19}{15},0,0,0\right),\\
E={}&\left(-\frac{115321}{43200},0,0,0,0,0\right).
\end{split}\label{eq:apprange3vectors}
\end{equation}
Write \(T^{(3)}_\sigma(\beta)=\sum_{p\ge0}\beta^pT_{\sigma,p}\).
The exceptional on-site bilinear has index \(z_0=3\) at an even
start and \(z_1=5\) at an odd start. The exact low-order identities are
\begin{equation}
\begin{gathered}
T_{\sigma,0}=0,\qquad T_{\sigma,1}e_{z_\sigma}=0,\\
(T_{\sigma,2})_{z_\sigma z_\sigma}=0,\qquad
(T_{\sigma,3})_{z_\sigma z_\sigma}=\frac1{100} .
\end{gathered}\label{eq:apprange3zeros}
\end{equation}
Here \(e_z\) denotes a standard coordinate vector. The other six
directions begin at order \(\beta\), and their coupling to the
exceptional direction begins at order \(\beta^2\). Define
\begin{equation}
\begin{split}
\Xi_{\beta,\sigma}
 &=\diag\!\left(\beta^{1/2+\mathbf1_{a=z_\sigma}}\right)_{a=0}^6,\\
\mathcal B_\sigma(\beta)
 &=\Xi_{\beta,\sigma}^{-1}T^{(3)}_\sigma(\beta)
   \Xi_{\beta,\sigma}^{-1}.
\end{split}\label{eq:apprange3scales}
\end{equation}
Equivalently, its \(a,b\) entry is divided by
\(\beta^{1+\mathbf1_{a=z_\sigma}+\mathbf1_{b=z_\sigma}}\).
Equation~\eqref{eq:apprange3zeros} makes each singularity removable,
so this entrywise definition is analytic without choosing a complex
square-root branch.

Reorder the basis into the odd indices \((0,1,2,6)\) followed by the
even indices \((3,4,5)\). The complete leading form is
\begin{equation}
\mathcal B_\sigma(0)=O_\sigma\oplus E_\sigma,
\qquad O_\sigma=\frac{I_4}{1000}+\frac{N_\sigma}{27000},
\label{eq:apprange3leading}
\end{equation}
where the two integer Hermitian matrices are
\begin{equation}
N_0=\begin{pmatrix}
783&-720i&695&-695\\
720i&783&645i&-695i\\
695&-645i&783&-720\\
-695&695i&-720&783
\end{pmatrix},
\label{eq:appN0}
\end{equation}
\begin{equation}
N_1=\begin{pmatrix}
783&645i&695&-720\\
-645i&783&-720i&695i\\
695&720i&783&-695\\
-720&-695i&-695&783
\end{pmatrix}.
\label{eq:appN1}
\end{equation}
The even blocks are
\begin{equation}
E_0=\begin{pmatrix}
1/100&3i/200&0\\
-3i/200&3/100&0\\
0&0&3/100
\end{pmatrix},
\label{eq:appE0}
\end{equation}
\begin{equation}
E_1=\begin{pmatrix}
3/100&0&0\\
0&3/100&3i/200\\
0&-3i/200&1/100
\end{pmatrix}.
\label{eq:appE1}
\end{equation}
Thus the entire seven-dimensional local algebra, including the cubic jump
direction and the slowly appearing bilinear direction, is represented.

For an exact positivity check, the leading principal minors of \(N_0\)
and \(N_1\), in the displayed order, are respectively
\begin{equation}
\begin{split}
&(783,\ 94689,\ 15701337,\ 1248187321),\\
&(783,\ 197064,\ 15701337,\ 1248187321).
\end{split}\label{eq:appNminors}
\end{equation}
They are all positive, so Sylvester's criterion gives
\(O_\sigma\succ I_4/1000\). After subtracting \(I_3/1000\),
each even block is, up to permutation and complex conjugation, the direct
sum of \(29/1000\) and
\[
\begin{pmatrix}9/1000&3i/200\\-3i/200&29/1000\end{pmatrix}.
\]
The latter has positive first diagonal entry and determinant
\(9/250000\). Therefore
\begin{equation}
\mathcal B_\sigma(0)\succ I_7/1000 .
\label{eq:apprange3floor}
\end{equation}
These principal-minor identities are an equivalent presentation of the
retained exact \(LDL^\dagger\) certificate; the companion also supplies
the original coefficients and elimination checks. The even-sector Schur
complement before the subtraction is \(1/400\). In particular,
positivity of the six faster directions alone has not been substituted
for positivity of the full singular leading form.

\subsection{Common analytic bounds}
The even-CAR adaptation and the finite-volume convergence criterion are
spelled out in Section~\ref{sec:uniform}. They use the full-Fock trace,
not a fixed-parity trace. Equation~\eqref{eq:clusterbound} bounds a local
even observable throughout \(|s|\le1/32\). For a nested commutator
starting on at most two cells, the sum of component norms is at most
\(6^m(m+1)!\): at the next step at most three grouped interactions
per occupied cell meet the anchor, and a commutator costs at most a factor
two in norm. Each resulting component has support on at most \(m+2\)
cells. Multiplication by \(B_b\) does not enlarge that anchor or its
norm. Hence
\begin{equation}
|f_m(s)|\le C_m:=4\,12^m(m+1)!,\qquad |s|\le1/32.
\label{eq:appCm}
\end{equation}
Same-parity products are even; cross-parity responses vanish identically.

For \(|\beta|\le1/64\), a Cauchy circle of radius \(1/64\)
remains within this disc. Substitution in \eqref{eq:localcoeff} gives
\begin{equation}
|T_j(A_k,\beta)_{ab}|
\le a_k:=\sum_{m=1}^k\frac{C_m64^{k-m}}{m!}.
\label{eq:appaK}
\end{equation}
The exact values needed here are
\begin{equation}
\begin{aligned}
a_1&=96,&a_2&=7872,\\
a_3&=531456,&a_4&=34427904,\\
a_5&=2209357824,&a_6&=141482508288.
\end{aligned}\label{eq:appaKvalues}
\end{equation}
For range two, the two temperature-dependent coefficients of
\eqref{eq:W2} have modulus less than one on this disc, because
\(11/12+1/64<1\) and \(11/12+3/64<1\). Thus
\begin{equation}
|T^{(2)}_\sigma(\beta)_{ab}|
\le539424< M_2:=2^{20}.
\label{eq:appM2}
\end{equation}
For range three, each coefficient
\(C_k+\beta D_k+\beta^2E_k\) in \eqref{eq:W3} has modulus
less than two on the same disc. Consequently
\begin{equation}
|T^{(3)}_\sigma(\beta)_{ab}|
\le2\sum_{k=1}^6a_k
=287453666880<M_3:=2^{39}.
\label{eq:appM3}
\end{equation}
All bounds are independent of ring size.

For an analytic entry \(T(\beta)=\sum_{p\ge0}t_p\beta^p\)
bounded by \(M\) on \(|\beta|\le1/64\), Cauchy's estimate and
a geometric sum give
\begin{equation}
\left|T(\beta)-\sum_{p=0}^d t_p\beta^p\right|
\le2M64^{d+1}\beta^{d+1},
\qquad 0<\beta\le1/128.
\label{eq:appgeneraltail}
\end{equation}
This estimate controls the actual Gibbs response, rather than only its
finite Taylor polynomial.

\subsection{Completion for range two}
With \(M=M_2\), the entrywise tail after the linear term is at most
\(2^{33}\beta^2\). Its norm on the two-dimensional odd block is
at most \(2^{34}\beta^2\). The on-site even scalar has tail at most
\(2^{39}\beta^3\) after its quadratic term. Using
\eqref{eq:apprange2margins}, throughout \(0<\beta\le2^{-43}\)
the odd blocks are bounded below by
\[
\beta\left(\frac13-\frac1{512}\right)I_2
\succ\frac\beta4 I_2.
\]
The intercell even scalar is at least
\(\beta(3/4-1/1024)>\beta/2\), and the on-site even scalar is at
least
\begin{equation}
\beta^2\left(\frac15-\frac1{16}\right)
=\frac{11}{80}\beta^2>\frac{\beta^2}{10}.
\label{eq:apprange2end}
\end{equation}
Since \(\beta\le1\), all directions have the common floor
\(T^{(2)}_\sigma(\beta)\succeq\beta^2I_3/10\).

\subsection{Completion for range three}
Every entry of \(\mathcal B_\sigma\) is an analytic entry of
\(T^{(3)}_\sigma\) divided by \(\beta^p\), with
\(p\in\{1,2,3\}\) and all lower coefficients zero.
Equation~\eqref{eq:appgeneraltail}, now with \(M=M_3\), gives
\begin{equation}
|[\mathcal B_\sigma(\beta)-\mathcal B_\sigma(0)]_{ab}|
\le2M_3 64^{p+1}\beta\le2^{64}\beta .
\label{eq:apprange3tail}
\end{equation}
A Hermitian seven-dimensional matrix has norm at most seven times its
maximum entry modulus. Therefore, for \(0<\beta\le2^{-78}\),
\begin{equation}
\norm{\mathcal B_\sigma(\beta)-\mathcal B_\sigma(0)}
\le\frac7{16384},\qquad
\frac1{1000}-\frac7{16384}>\frac1{2000}.
\label{eq:apprange3end}
\end{equation}
Together with \eqref{eq:apprange3floor}, this proves
\(\mathcal B_\sigma(\beta)\succeq I_7/2000\).
Congruence by \(\Xi_{\beta,\sigma}\) then gives
\begin{equation}
T^{(3)}_\sigma(\beta)
\succeq\frac{\Xi_{\beta,\sigma}^2}{2000}
\succeq\frac{\beta^3}{2000}I_7,
\label{eq:apprange3physical}
\end{equation}
because \(\beta\le1\).

Finally, a jump's nonidentity coefficient vector has squared Euclidean
norm \(\tau(\widetilde L^\dagger\widetilde L)\). Identity
components have zero response in \eqref{eq:localresponse}. Summing the
appropriate common floor over arbitrary complex, possibly inhomogeneous
jump families proves \eqref{eq:uniformdrift}. Shorter intervals embed in
the stated interval algebra. The coherent contribution vanishes by
\eqref{eq:witness}; exact stationarity forces \(S=0\), then
\([K,H]=0\). No size-independent bound on \(\norm W\) was used
or established.

\section{The finite interacting lower certificate}\label{app:lower}
This appendix records the finite objects and the analytic join used in \eqref{eq:Bfloor}. The data are part of the mathematical specification of the witness. All matrix entries and inequalities in the certificate are rational, or have rational real and imaginary parts.

\subsection{Literal witness and response}
The file \texttt{energy\_witness.json} in the companion's inherited lower-certificate directory gives the coefficient of each power of \(X=2H_{6,1/2}\) in each \(f_q(X)\) of \eqref{eq:WE}. The key is \texttt{pure\_energy\_coefficients\_H2}, with powers in ascending order. There are seven stored temperature slots; the last is identically zero, leaving \(q=0,\ldots,5\). The same file gives the raw ordered-Majorana coefficients under \texttt{W\_polynomial}. These are two exact representations of the same witness, not two witnesses.

Let \(F_k\) be the coefficient of \(\beta^k\) in \eqref{eq:dualF}. The response array retains \(k=0,\ldots,9\), in all \(226\) real covariance coordinates. Converting those coordinates to a Hermitian dual matrix uses the transpose convention fixed by \(\tr(FQ)\). It retains all four complex blocks of dimensions \(7,8,7,8\), rather than replacing them by their real parts.

The amplitude weights \(w_a\) in \eqref{eq:rescaling}, in the original degree-lexicographic local basis, are
\begin{align*}
w^{(0)}&=(1,1,1,1,0,2,2,2,2,0,2,2,2,2,2),\\
w^{(1)}&=(1,1,1,1,2,2,2,0,2,2,2,2,2,2,2).
\end{align*}
For the matrix entry \(ab\), a term of thermal order \(k\) becomes a term of degree \(2k+w_a+w_b-12\) in \(t\). The \(1042\) coordinate positions with a negative degree vanish exactly. The remaining finite contribution is
\begin{equation}
B_{\rm fin}(t)=\sum_{p=0}^{10}C_pt^p.
\label{eq:Bfinite}
\end{equation}
The matrices \(C_7,C_8,C_9,C_{10}\) are nonzero. Omitting them would not be justified by a bound on the thermal series after order nine.

\subsection{An affine positivity certificate}
Set
\[
\delta=10^{-10},\qquad T=2^{-35}.
\]
For the four parity/start blocks, the supplied exact triangular factors have strictly positive rational pivots and establish
\begin{equation}
C_0-\delta I\succeq0,\qquad
C_0+TC_1-\tfrac{\delta}{3}I\succeq0.
\label{eq:affinefloor}
\end{equation}
The first factors are in \texttt{DRE12\_energy\_separator.json}; the second are in \texttt{analytic\_affine.json}. Each identity is verified as an equality of rational complex matrices. Convexity, with weights \(1-t/T\) and \(t/T\), gives
\begin{equation}
C_0+tC_1\succeq\tfrac{\delta}{3}I
\qquad(0\le t\le T).
\label{eq:affineinterval}
\end{equation}
This argument keeps the relation between \(C_0\) and \(C_1\), rather than estimating the latter alone.

For a Hermitian matrix \(A\), put
\[
\|A\|_{\mathrm{row}}
=\max_a\sum_b\bigl(|\Re A_{ab}|+|\Im A_{ab}|\bigr).
\]
It bounds the operator norm. The exact row sums in the same certificate give
\begin{equation}
\left\|\sum_{p=2}^{10}C_pt^p\right\|
\le\sum_{p=2}^{10}\|C_p\|_{\mathrm{row}}T^p
<2.56\cdot10^{-17}.
\label{eq:finiteremainder}
\end{equation}
The displayed decimal is explanatory; the verifier compares the exact fractions.

\subsection{The omitted exponential and normalization}
Let \(u_q\) be the sum of the absolute real and imaginary coefficients of \(W_q\) in the raw Majorana expansion. Each monomial has norm one, so \(\|W_q\|\le u_q\). Write
\begin{equation}
K_{\rm tail}
=\sum_{q=0}^5 u_q\frac{12^{10-q}}{(10-q)!}.
\label{eq:Ktail}
\end{equation}
The six \(u_q\) are regenerated from the actual witness. Since \(\|H\|\le12\), the contribution omitted after total thermal order nine from \(\beta^qW_q\) is bounded by
\[
\beta^{10}u_q e^{12\beta}
\frac{12^{10-q}}{(10-q)!}.
\]
One diagonal covariance direction has dissipative norm at most two, and either off-diagonal direction has norm at most four. Repetition at six translations costs at most \(24\) per coordinate. Bounding the row norm of the resulting \(30\)-dimensional dual matrix costs at most another factor \(30\). On the stated interval \(e^{12\beta}\le2\). Since \(\|D(t)\|\le1\) for \(t\le1\), the true response therefore obeys
\begin{equation}
\|B(t)-B_{\rm fin}(t)\|
\le1440K_{\rm tail}\beta^4.
\label{eq:trueBtail}
\end{equation}
The power is four because the discarded unscaled response starts at \(\beta^{10}\) and \(t^{-12}=\beta^{-6}\).

The exact rational test is
\begin{equation}
\sum_{p=2}^{10}\|C_p\|_{\mathrm{row}}T^p
+1440K_{\rm tail}(2^{-70})^4
\le\frac{\delta}{12}.
\label{eq:totalBtail}
\end{equation}
Combining \eqref{eq:affineinterval} and \eqref{eq:totalBtail} proves \eqref{eq:Bfloor}. The same raw coefficients give
\[
\sum_{q=0}^5u_q(2^{-70})^q\le1/128,
\qquad
z_\beta\le e^{12\beta}\le(1-12\beta)^{-1}\le2.
\]
These establish the normalization bounds in \eqref{eq:normalizations}. The duality calculation in \eqref{eq:lower} then uses the true Gibbs state, not a truncated density matrix.

\section{Certificate files and independent checks}\label{app:files}
The companion separates unchanged scientific inputs from outputs generated during manuscript preparation. The principal exact objects are as follows.
\begin{itemize}
\item \texttt{science/DRE15/data/GRAM\_CERTIFICATE.json}: the eight matrices and polynomial columns in \eqref{eq:Gramconstruct}, their positivity floors, and the \(226\)-coordinate coefficients.
\item \texttt{science/DRE15/data/COMMUTANT\_N6.json}: the complete commutant within \(\mathcal A\); \texttt{MAPS\_0\_TO\_6.json}: the seven exact maps in \eqref{eq:Mmaps}.
\item \texttt{science/DRE15/inherited\_lower/DRE13/data/}: the pure-energy witness, source response and affine endpoint certificate used above.
\item \texttt{science/DRE4/} and \texttt{science/DRE5/}: local Clifford coefficient calculations, uniform analytic bounds and independent finite-density controls for Theorem~\ref{thm:uniform}.
\item \texttt{science/DRE2/}: symbolic bandwidth and interpolation checks, nonlinear Fock-space controls and the three-mode exact construction for Section~\ref{sec:free}.
\end{itemize}
The \(1582=7\cdot226\) coefficient-reconstruction equalities for the positive covariance, its eight positive Gram floors, and the \(384=6\cdot64\) cancellation equations have an exact-arithmetic replay. The nonzero order-six control is checked separately. Its first nonzero pairing in the stored basis order is
\begin{equation}
\frac{1058742375765975151175519}{26796778070824640839680}.
\label{eq:nonzero}
\end{equation}
This component identifies the supplied certificate convention; it is not a basis-independent norm. The analytic lower replay checks both leading and affine endpoint factorizations, all finite rescaled powers and the true-exponential bound. These finite checks complement the analytic arguments; they do not by themselves prove the all-size statements.

The selected Lean excerpts document only the accepted scope in Section~\ref{sec:verification}. The companion's reproduction note distinguishes newly rerun checks from preserved source results, and records the requirements for a future complete formal rebuild. The source/version index identifies the primary manuscripts used for comparison, including the full texts that remained inaccessible.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}